\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.96in,top=0.8in,bottom=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor,tikz,microtype}
\usepackage[hidelinks]{hyperref}
\definecolor{accent}{HTML}{075C61}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\PM}{\mathcal M}
\newcommand{\HH}{\mathsf H}
\newcommand{\core}{\mathcal C}
\newcommand{\poly}{\mathcal P}
\newcommand{\R}{\mathbb R}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\hypersetup{pdftitle={Entropy across three-edge cuts and counting perfect matchings},pdfauthor={},pdfsubject={Proposed counting bounds for bridgeless cubic graphs}}
\title{\vspace{-1.2em}\bfseries Entropy across three-edge cuts\\and counting perfect matchings}
\author{}
\date{\small 16 November 2026\quad\textcolor{accent}{Research draft for Proofs and People}}
\begin{document}
\maketitle
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000026}{\underline{Proofs and People project P000026}} to join the team or volunteer to coordinate it.\par}\medskip

\vspace{-1.4em}
\begin{abstract}
We give a proposed entropy proof that a connected bridgeless cubic multigraph on $n$ vertices has at least $2^{(n+2)/414}$ perfect matchings. We also bound the number crossing every three-edge cut exactly once. If $D$ is the number of edges minus the real rank of the three-edge cut vectors, that number is at least $3\cdot2^{(D-2)/86}$. The second statement gives the dimension-dependent conclusion requested in Conjecture~6.7 of Abdi, Cornu\'ejols, Dadush and Dalirrooyfard. Both arguments share an entropy identity for gluing across three-edge cuts. The remaining ingredients are a constrained random walk inside each terminal piece, a short proof of the ten-$K_4$ switching configuration of Esperet et al., and a partial triangle-expansion version of the Fisher correspondence. The proofs use Edmonds' matching polytope theorem and are independent of the supplementary computations.
\end{abstract}

\section{Statements, history and the proof idea}
All graphs are finite and loopless. Parallel edges are distinguished. Write $\PM(G)$ for the perfect matchings of $G$, $m(G)=|\PM(G)|$, and $\delta(S)$ for the edges with exactly one endpoint in $S$. A graph is cubic if every vertex has degree three. Put
\begin{align*}
 \core(G)&=\{M\in\PM(G):|M\cap C|=1\text{ for every three-edge cut }C\},\\
 D(G)&=|E(G)|-\operatorname{rank}_{\R}\{\one_{\delta(S)}:|\delta(S)|=3\}.
\end{align*}
The singleton cuts are included in this rank. Entropies are in bits; $\ln$ denotes the natural logarithm.

\begin{theorem}\label{thm:all}
A connected bridgeless cubic multigraph $G$ on $n$ vertices satisfies
\[
                         m(G)\ge 2^{(n+2)/414}.
\]
\end{theorem}
\begin{theorem}\label{thm:core}
For every connected bridgeless cubic multigraph,
\[
             |\core(G)|\ge 3\cdot2^{(D(G)-2)/86}\ge 2^{D(G)/86}.
\]
\end{theorem}
For a graph with $c$ connected components the same proofs, applied componentwise, give $m(G)\ge2^{(n+2c)/414}$ and $|\core(G)|\ge3^c2^{(D(G)-2c)/86}$.

Petersen proved existence of a perfect matching in a bridgeless cubic graph in 1891~\cite{petersen}. Lov\'asz and Plummer asked in the 1970s for exponentially many, as recorded in their book~\cite[Conjecture~8.1.8]{lp}. Voorhoeve settled the cubic bipartite case in 1979~\cite{voorhoeve}; the permanent method eventually led to Schrijver's theorem for all regular bipartite graphs~\cite{schrijver} and Gurvits' polynomial proof~\cite{gurvits}. For a cubic bipartite graph on $n$ vertices, the Schrijver bound is $(4/3)^{n/2}$.

The nonbipartite problem resisted these methods. Edmonds, Lov\'asz and Pulleyblank obtained a linear bound through the matching polytope and brick decompositions~\cite{elp}. Esperet, Kardo\v{s} and Kr\'al' obtained the first superlinear bound in work announced in 2009~\cite{ekk}. Chudnovsky and Seymour proved the planar case in a 2008 manuscript, published in 2012~\cite{cs}. The full conjecture was resolved by Esperet, Kardo\v{s}, King, Kr\'al' and Norine in a December 2010 preprint, published in 2011, with $m(G)\ge2^{n/3656}$~\cite{ek}. Otte's 2014 thesis improved their numerical constant to $1686$ using transfer matrices and a finite verification~\cite{otte}. 

Barvinok gave a geometric proof of exponential growth when there are no nontrivial cuts of size at most three~\cite{bar}. Abdi, Cornu\'ejols, Dadush and Dalirrooyfard obtained a broader polyhedral bound, including exponential growth of $\core(G)$ whenever $D(G)$ is a fixed positive fraction of $|E(G)|$~\cite[Theorem~6.3]{acdd}. Their Conjecture~6.7 asks for an exponent proportional to $D(G)$ itself. Theorem~\ref{thm:core} supplies such an exponent in the cubic setting, including graphs where $D(G)/|E(G)|$ tends to zero.

A September 2026 preprint of OpenAI also studies maximum entropy at prescribed matching means, face dimensions and triangle expansions~\cite{oai}. Its tight-cut coupling is the same marginal-preserving construction used below. That paper's analytic argument uses exponential families and covariance; the estimate here uses a constrained walk and conditions on a fixed vertex star.

\lead{Why entropy fits the cuts.} A matching law is \emph{balanced} if each edge has probability $1/3$. At a vertex, the chosen edge is a uniform three-way choice. When two balanced laws are glued across a three-edge cut, only this choice has to be shared. All the remaining randomness on both sides survives. The useful quantity on a piece $Q$ is therefore
\begin{equation}\label{eq:bdef}
 b(Q)=\max_{M\text{ balanced on }Q}\HH(M)-\log_2 3
     =\max_{M\text{ balanced on }Q}\HH(M\mid J_v),
\end{equation}
where $J_v$ is the edge chosen at any fixed vertex $v$. This value is independent of $v$.

\lead{How the ingredients relate to earlier work.} Balanced laws, reductions at small cuts and independently switchable alternating cycles are central to the proof of Esperet et al.~\cite[Sections~2--5]{ek}. Our calculation retains the entropy of the balanced law while adding the switching choices. The local walk uses the coordinate-freezing method of Lovett and Meka~\cite[Sections~2.1 and~4]{lm}. Its one-sided cubic energy estimate is proved below. The ten-$K_4$ configuration is Lemma~18 of Esperet et al.~\cite{ek}; we give a smaller state argument because the sampled matching crosses every global three-edge cut once. The final parity count comes from Fisher's conversion between polygon configurations and dimers~\cite{fisher}; Ciucu, Liu and Yang give its exact cubic full-expansion count~\cite{cly}. The partial-expansion estimate below is the form needed here.

The proposed contributions are the combined entropy calculation, the ensuing dimension bound, and the explicit constants obtained from these local estimates. The manuscript is an AI-generated proposed proof prepared for independent mathematical checking.

\section{Balanced laws and the terminal pieces}
Edmonds' theorem~\cite{edmonds} describes the matching polytope as
\begin{equation}\label{eq:edmonds}
 \poly(G)=\left\{x\ge0:x(\delta(v))=1\ (v\in V),\quad
                  x(\delta(S))\ge1\ (|S|\text{ odd})\right\}.
\end{equation}
In a bridgeless cubic graph, an odd cut has odd size and cannot have size one. Hence $u=\one/3$ belongs to $\poly(G)$ and is the mean of a balanced law. For such a law, the number of matching edges in a three-edge cut is odd and has expectation one. It is therefore one almost surely. This is Claim~3 in~\cite{ek}.

Call a connected bridgeless cubic graph a \emph{terminal piece} when each of its three-edge cuts isolates a vertex. For a piece $Q$ of order $q$, let $d(Q)=\dim\poly(Q)$. Since the only tight odd-cut constraints at $u$ are the vertex constraints, $\poly(Q)$ contains a relative neighbourhood of $u$ in their affine space. If $A$ is the unsigned vertex-edge incidence matrix, then
\begin{equation}\label{eq:dimension}
 d(Q)=\dim\ker A=q/2+\epsilon_Q,\qquad
 \epsilon_Q=\begin{cases}1&Q\text{ bipartite},\\0&Q\text{ nonbipartite}.\end{cases}
\end{equation}
Indeed a relation among its rows assigns opposite numbers to adjacent vertices, leaving one degree of freedom precisely in the bipartite case. These are also the familiar linear dimension bounds behind earlier matching counts~\cite{elp,lp}.

The two-vertex piece consists of three parallel edges and has three matchings. At order four there are exactly two connected possibilities, $K_4$ and a four-cycle with two opposite edges doubled. To see this, the degree equations on four vertices make opposite edge multiplicities equal, and the three multiplicities sum to three. The latter graph has a balanced law of entropy $\log_2 3+2/3$: give probability $1/3$ to the pair of single edges and $1/6$ to each of the four pairs of parallel-edge choices.

Every terminal piece on at least six vertices is simple and triangle-free. A triangle is itself a nontrivial three-cut shore. If $ab$ is a parallel pair, the other neighbours $c,d$ of $a,b$ are distinct, since otherwise the remaining edge at their common neighbour would be a bridge. The set $\{a,b,c\}$ then has a nontrivial three-edge boundary. This also explains why the small multigraph case is handled separately.

We shall prove the two quantitative estimates
\begin{equation}\label{eq:piececlaims}
           q+36\le206\,b(Q),\qquad d(Q)-2\le86\,b(Q)
                 \qquad(Q\ne K_4, q\ge4).
\end{equation}
For $K_4$, $b(Q)=0$ and $d(Q)=2$. These estimates are the only local numerical input needed by either theorem.

\section{Entropy inside a piece}\label{sec:local}
The small and large orders are controlled by two elementary estimates. The first spreads a prescribed group of matchings into a balanced law. The second lets their means move in many directions.

\subsection{Mixing in a prescribed group}
For any matching law on a terminal piece with mean $z$, the vector
\[
                              y=(6u-z)/5
\]
is a matching mean. Its vertex sums are one and its entries are at least $1/5$. Every nontrivial odd cut has at least five edges, so~\eqref{eq:edmonds} applies. Thus a prescribed law can always be given weight $1/6$ in a balanced law.

There are at least $d(Q)+1\ge q/2+1$ matchings. At a fixed vertex some edge is used by at least $(q+2)/6$ of them. For $q\ge6$ this gives at least two by integrality; the four-vertex exception was counted above. Choose $s\ge\max\{2,(q+2)/6\}$ such matchings and mix their uniform law with weight $1/6$. Conditioned on their common value of $J_v$, each receives probability at least $1/(2s)$. Concavity of entropy shows that the least entropy subject to these lower bounds occurs when the remaining mass is placed on one of the $s$ matchings. The corresponding value of $J_v$ has probability $1/3$. Consequently
\begin{equation}\label{eq:phi}
 b(Q)\ge\phi(s),\qquad
 \phi(s)=\frac13\left(\log_2(2s)-\frac{s+1}{2s}\log_2(s+1)\right).
\end{equation}
The function extends to real $s\ge1$, is increasing and concave, and
\[
        3\ln(2)\phi'(s)=\frac1{2s}+\frac{\ln(s+1)}{2s^2}.
\]
The entropy facts used here and below are the chain rule, concavity, and entropy at most the logarithm of the support size~\cite[Chapter~2]{ct}.

\subsection{A walk that preserves the three means at one vertex}
Fix $q\ge6$. Let
\[
 W=\{x:Ax=0,\quad x_e=0\ (e\in\delta(v))\},\qquad d=\dim W\ge d(Q)-2.
\]
Only two extra equations are needed at $v$, since the three coordinates already sum to zero. Whenever $x\in W$ and $x_e\ge-1$ for every edge, $u+rx$ is a matching mean for $r=2/15$, by the $1/5$ bound above. The zero vertex sums also imply $x_e\le2$.

Use a small-step projected walk, as in the edge-walk principle of Lovett and Meka~\cite{lm}. Put $t=15/8$, $\alpha=\sqrt{t/N}$ and $\eta=\alpha\sqrt{|E(Q)|}<1/2$, taking $N$ sufficiently large. Start at $X_0=0$. Before step $i+1$, freeze permanently every coordinate at most $-1+\eta$, and let $P_i$ be the orthogonal projection onto the subspace of $W$ vanishing on these coordinates. For a fresh vector of independent fair signs $\varepsilon_i$, set
\[
                         X_{i+1}=X_i+\alpha P_i\varepsilon_i.
\]
Each coordinate moves by at most $\eta$, so $X_i\ge-\one$. Every increment has conditional mean zero. The final vector $X=X_N$ has mean zero and belongs to $W$. Since $\cosh a\le e^{a^2/2}$, successive conditioning gives, for any $w\in\R^{E(Q)}$,
\begin{equation}\label{eq:mgf}
       \E e^{\lambda\langle X,w\rangle}
             \le \exp\!\left(\lambda^2t\|P_Ww\|^2/2\right).
\end{equation}
Here $P_W$ is projection onto $W$; every $P_i$ projects onto a subspace of $W$.

\lead{Why freezing cannot stop the walk too early.} Write $a=1-\eta$. At a vertex with one frozen incident coordinate, that coordinate is at most $-a$ and the other two sum to at least $a$. Its three squares sum to at least $3a^2/2$. With two frozen coordinates the sum is at least $6a^2$. Three cannot freeze. Summing over vertices, each frozen edge is counted twice, and the number frozen is at most $2\|X_i\|^2/(3a^2)$. Thus, with $s_i=\E\|X_i\|^2$,
\begin{equation}\label{eq:energy}
 s_{i+1}\ge s_i+\alpha^2\left(d-\frac{2s_i}{3(1-\eta)^2}\right),
 \qquad
 \liminf_{N\to\infty}s_N\ge\frac32d(1-e^{-2t/3}).
\end{equation}
The increase of squared length is $\alpha^2\operatorname{rank}P_i$ in conditional expectation, and freezing one coordinate costs at most one dimension. Solving the resulting geometric recurrence gives the limit. The one-sided barrier uses the cubic vertex equations to obtain the factor $3/2$.

\subsection{Turning movement into conditional entropy}
Given $X$, choose a random matching $M$ of mean $u+rX$. Such a choice exists by~\eqref{eq:edmonds}; $X$ has finite support at each $N$. This law is balanced overall. Moreover $J_v$ is independent of $X$, since each of its three conditional probabilities is exactly $1/3$.

For a fixed matching $M_0$, put $w=\one_{M_0}-u$. We improve the variance bound slightly by projecting away the prescribed star at $v$:
\begin{equation}\label{eq:radius}
                         \|P_Ww\|^2\le(q-3)/3=:R^2.
\end{equation}
Indeed $Aw=0$ and $\|w\|^2=q/3$. The vector $z=w-P_Ww$ has zero vertex sums and agrees with $w$ on $\delta(v)$, where its squared norm is $2/3$. At each of the three neighbours of $v$, its other two coordinates sum to the negative of the prescribed star coordinate. Their squares sum to at least half its square. The six edges are distinct because the graph is simple and triangle-free. They contribute another $1/3$ to $\|z\|^2$. Orthogonality proves~\eqref{eq:radius}.

Let $p$ be the probability of $M_0$ conditional on its value of $J_v$. Conditioning on $J_v$ leaves the law of $X$ unchanged. Restricting the expectation of a nonnegative random variable further to $M=M_0$ increases it by at most $1/p$. Applying Jensen to~\eqref{eq:mgf} yields
\[
 \lambda\E[\langle X,w\rangle\mid M=M_0]
       \le \lambda^2tR^2/2-\ln p.
\]
Average over $M_0$ and use $\E[\one_M\mid X]=u+rX$. After maximizing over $\lambda$,
\begin{equation}\label{eq:entropyenergy}
             \HH(M\mid J_v)\ln2
                    \ge \frac{r^2(\E\|X\|^2)^2}{2tR^2}.
\end{equation}
This is an exponential-moment entropy comparison, proved directly here so that the conditioning is explicit. In particular, preserving the star prevents the loss of $\log_2 3$ in every piece.

Combining~\eqref{eq:energy}--\eqref{eq:entropyenergy} and taking $N\to\infty$ gives
\begin{equation}\label{eq:gamma}
 b(Q)\ge 4\gamma\,\frac{(d(Q)-2)^2}{q-3},\qquad
 \gamma=\frac{(1-e^{-5/4})^2}{125\ln2}>\frac{47}{8000}>\frac1{171}.
\end{equation}
The argument uses finite martingale increments and their squared displacement.

\subsection{The two numerical estimates}
For the first inequality in~\eqref{eq:piececlaims}, use $b(Q)\ge\phi(2)$ when $q\le10$. For even $10\le q\le200$, the concave function $206\phi((q+2)/6)-(q+36)$ is positive at both ends; at $200$ it exceeds $0.1816$. For $q\ge202$,~\eqref{eq:gamma} and $d(Q)\ge q/2$ give
\[
 206b(Q)\ge\frac{206\cdot47}{8000}\frac{(q-4)^2}{q-3}\ge q+36.
\]
The margin at $202$ exceeds $0.4253$, and the derivative of the left side is $(206\cdot47/8000)(1-(q-3)^{-2})>1$ thereafter. This proves $q+36\le206b(Q)$.

For the second inequality, a bipartite piece has $d(Q)-2=(q-2)/2$. Equation~\eqref{eq:gamma} gives $(d(Q)-2)/b(Q)\le(q-3)/(2\gamma(q-2))<86$. For a nonbipartite piece, $d(Q)-2=(q-4)/2$. For $q\ge100$ the estimate $\gamma>47/8000$ gives
\[
              \frac{d(Q)-2}{b(Q)}\le
                    \frac{q-3}{2\gamma(q-4)}<86.
\]
For $q\le10$ use $\phi(2)$; on $10\le q\le98$ use concavity of $86\phi((q+2)/6)-(q-4)/2$ and check the endpoints. The four-vertex doubled square has $b(Q)\ge2/3$ and $d(Q)=3$, as already computed. This completes~\eqref{eq:piececlaims}.

The choices $t=15/8$ and the displayed rational rounding keep the constants simple. The quantity $(1-e^{-2t/3})^2/t$ is maximized when $e^z=2z+1$ for $z=2t/3$; its positive solution is about $1.2564$, very close to $5/4$ used here. This identifies the optimization in the walk time explicitly.

\section{Gluing, entropy and the dimension bound}\label{sec:glue}
Split a connected graph on any three-edge cut having at least three vertices on each shore. Both shores are connected, since otherwise two components would require at least four outgoing edges. Contracting either shore to a vertex produces a cubic bridgeless graph; discard contracted loops. Continue until every piece is terminal. Each split produces pieces of order at least four and reduces the order, so the process terminates. The original two-vertex graph is treated directly.

The pieces form a tree $T$. A tree edge distinguishes a vertex, called a \emph{port}, at each end, together with a pairing of their three edge ends. Old ports survive in one child at every split, so ports in a terminal piece are distinct. Reversing a split deletes the paired ports and joins the edge ends. If the orders are $q_i$, then
\begin{equation}\label{eq:orders}
                       |V(G)|=2+\sum_i(q_i-2).
\end{equation}
This is a cut-contraction tree of the type used in~\cite[Section~3]{ek}, restricted to three-edge cuts. Two-edge cuts need no separate recursion in this proof; terminal pieces satisfy the same odd-cut slack estimates regardless of their even cuts.

Choose on each piece a balanced law attaining~\eqref{eq:bdef}. Sample a root matching. At each child sample its law conditionally on agreeing with the edge chosen at the parent port. This preserves its prescribed marginal law, since the parent port is uniform. The local matchings glue to a global matching. This coupling is the entropy form of tight-cut gluing; compare~\cite[Lemma~2.1]{oai}. Cutting the matching back up recovers the tuple. By the entropy chain rule,
\begin{equation}\label{eq:H0}
                H_0=\log_2 3+\sum_i b(Q_i).
\end{equation}
The law is globally balanced and therefore supported on $\core(G)$. This is the common calculation behind both theorems.

\lead{Why dimensions lose two per join.} The minimal face of $\poly(G)$ containing $u$ is $F(G)=\operatorname{conv}\{\one_M:M\in\core(G)\}$. Exactly the three-edge odd-cut inequalities are tight at $u$, along with the vertex equations already among them; nonnegativity is strict. Thus $\dim F(G)=D(G)$.

A point in the relative interior of a finite polytope is the mean of a law assigning positive probability to every vertex. Consequently every vertex of $F(G)$ can appear in a balanced law. Cutting such a law on a three-cut gives balanced laws in the two smaller graphs, supported on their corresponding minimal faces. The face $F(G)$ therefore embeds affinely into the compatible pairs of these smaller faces. The two three-coordinate port projections each span the full two-dimensional simplex: all three chosen port edges occur under a balanced law. Requiring the two projections to agree imposes two independent equations. Inductively,
\begin{equation}\label{eq:D}
                         D(G)\le2+\sum_i(d(Q_i)-2).
\end{equation}
The affine embedding is injective even when a strand passes through several ports. A strand records the same edge value along the path of the tree; an invisible closed strand would give a nonbacktracking closed walk in a tree. Equivalently, reverse the contractions in their original order. Crossing three-edge cuts cause no extra assumption in this argument, since it uses the actual balanced faces.

Now~\eqref{eq:piececlaims},~\eqref{eq:H0} and~\eqref{eq:D} give
\[
 \log_2|\core(G)|\ge H_0\ge\log_2 3+\frac{D(G)-2}{86},
\]
proving Theorem~\ref{thm:core}. On two vertices $D=2$ and $|\core(G)|=3$. A long tree of $K_4$ pieces illustrates the role of $D$: its glued balanced law can have just three outcomes. Such graphs are the Klee graphs obtained by repeated triangle expansion; their construction and unique three-edge-colouring are described by Cygan, Pilipczuk and \v{S}krekovski~\cite[Section~1 and Lemma~2.1]{cps}. They obtain $3\cdot2^{(n+12)/60}$ matchings for this class when $n\ge8$. The ordinary matching count needs choices that sometimes cross an interface three times, which we construct next.

\section{Where a tree of tetrahedra acquires extra choices}\label{sec:switches}
In $T$, simultaneously remove its $K_4$ leaves, contracting their disjoint triangles in $G$. An isolated piece is left in place. Denote the new tree by $T'$, its graph by $G'$, and $h=|V(G')|$. Matchings of $G'$ extend uniquely across the removed triangles if each such interface is crossed once. If the tree is emptied, it originally had two adjacent $K_4$ nodes and $G$ is the six-vertex triangular prism, for which the result is immediate. For the moment assume $T'$ has at least two nodes.

\subsection{A new leaf gives a local choice}
Let $a$ be the number of $K_4$ leaves of $T'$. Each had at least one removed leaf next to it. Its original shore is a triangle $xyz$ with $x$ replaced by a triangle, and possibly $y,z$ replaced too. If the outside matching enters at $x$, with probability $1/3$ under the law~\eqref{eq:H0}, the two fillings below have identical exterior matching edges.
\begin{center}
\begin{tikzpicture}[scale=.78]
\foreach \shift/\alt/\lab in {0/0/{ordinary filling},6/1/{alternative filling}}{
\begin{scope}[xshift=\shift cm]
\coordinate (x0) at (0,1.7);\coordinate (x1) at (-.8,.4);\coordinate (x2) at (.8,.4);
\coordinate (y) at (-1,-1);\coordinate (z) at (1,-1);\coordinate (o) at (0,2.4);
\draw[gray!60] (x0)--(x1)--(x2)--cycle (x1)--(y)--(z)--(x2) (o)--(x0);
\draw[accent,very thick] (o)--(x0);
\ifnum\alt=0 \draw[accent,very thick] (x1)--(x2) (y)--(z);
\else \draw[accent,very thick] (x1)--(y) (x2)--(z);\fi
\foreach \p in {x0,x1,x2,y,z}{\fill[accent] (\p) circle (2pt);}
\node[left] at (y) {$y$};\node[right] at (z) {$z$};
\node[below] at (0,-1.25) {\small\lab};
\end{scope}}
\end{tikzpicture}
\end{center}
The second filling uses all three edges into the small triangle replacing $x$. Expanded corners at $y,z$ extend either filling uniquely. This is the local alternating-cycle mechanism used by the small-cut arguments of~\cite{ek}.

\subsection{Ten pieces along a path}
For each maximal path of degree-two $K_4$ nodes in $T'$, take disjoint consecutive ten-node blocks and leave a remainder of at most nine nodes. Let $f$ be the total number of full blocks.

Label the three possible single crossing edges $1,2,3$ at one end of a path and transport the labels through the three matchings of each $K_4$. Then each single state passes unchanged through a node. Write $*$ for using all three crossing edges. If $c$ is the label of the edge joining the two ports of a node, its transition matrix is
\[
 T_c(j,j)=1\ (j=1,2,3),\qquad T_c(c,*)=T_c(*,c)=1,
 \quad\text{all other entries zero}.
\]
For example, the two actual surviving vertices can match each other, giving $c\to c$, or both match through a port, giving $c\to *$ or $*\to c$. The other two single states match the two surviving vertices through opposite ports. If an edge bypasses the surviving vertices, its selected status is recorded at both boundaries.

\begin{lemma}\label{lem:ten}
Every product of ten matrices from $T_1,T_2,T_3$ has a single-state diagonal entry at least two.
\end{lemma}
\begin{proof}
Let $S_j(t)$ be the set of starting single labels reaching $j$ after $t$ nodes. These three sets only grow, start at singletons, and can gain at most six elements in total. Suppose no label has two routes back to itself. For the word $c_1\cdots c_s$ put $u_t=|S_{c_t}(t-1)|$. The excursion $c_t\to *\to c_{t+1}$ shows that $c_{t+1}\notin S_{c_t}(t-1)$, or there would be a second return route to that label, followed by identity transitions to the end. Thus
\[
 |S_{c_{t+1}}(t+1)|\ge u_t+1.
\]
If $\Delta_{t+1}$ is the growth of this particular set at step $t+1$, then $u_{t+1}\ge u_t+1-\Delta_{t+1}$. Since $u_1=1$ and $\sum\Delta_{t+1}\le6$, we get $u_s\ge s-6$. As $u_s\le3$, necessarily $s\le9$.
\end{proof}
This is the ten-$K_4$ configuration from~\cite[Lemma~18]{ek}. Their lemma works for arbitrary balanced local configurations. Here the initial global law meets every interface once, reducing the argument to four states. Fix a successful starting label and one alternative trajectory in each block. The initial law has that label with probability $1/3$, and the two trajectories agree on both boundaries.

\subsection{Keeping both the original entropy and the extra bits}
Leaf shores and the ten-node blocks have disjoint interiors, including their previously contracted triangles. At each eligible region toss an independent fair coin to choose one of its two fillings. All exterior matching edges stay fixed. The resulting matching recovers the initial matching and all coins: its boundary gives the starting label, and the unique ordinary filling uses only single states at all interfaces. Reset each region to that filling. Unchanged regions are already in it. This recovery also covers bypass edges because their boundary statuses were preserved.

It follows from the entropy chain rule and injectivity that, for $L=\log_2 m(G)$,
\begin{equation}\label{eq:bits}
                        L\ge H_0+(a+f)/3.
\end{equation}
Taking a single matching with many alternating cycles would give only the last term. Recoverability is what permits addition of that term to the entropy already present in the pieces.

\section{Counting vertices and restoring the triangles}\label{sec:finish}
Let $j$ count the nodes of $T'$ different from $K_4$, and $B$ its $K_4$ nodes of degree at least three. A tree has at most its number of leaves minus two branching nodes, so $B\le a+j$. Suppressing all degree-two $K_4$ nodes leaves $j+a+B$ nodes. There is at most one maximal suppressed path on each resulting edge, and it has at most nine nodes outside the ten-node blocks. The total number $k_4$ of $K_4$ nodes in $T'$ is therefore at most
\[
 k_4\le a+B+10f+9(j+a+B)\le20a+19j+10f.
\]
Using~\eqref{eq:orders},~\eqref{eq:piececlaims} and~\eqref{eq:bits},
\begin{align}
 h&\le2+40a+20f+\sum_{Q_i\ne K_4}(q_i+36)\notag\\
  &\le206\left(\log_2 3+\sum_i b(Q_i)+(a+f)/3\right)\le206L.\label{eq:h}
\end{align}
Here $b(K_4)=0$, $2\le206\log_2 3$ and $40,20\le206/3$. If $T'$ is a singleton piece,~\eqref{eq:h} follows directly from~\eqref{eq:H0} and~\eqref{eq:piececlaims}, or from $h=4$ for $K_4$.

A direct comparison $n\le3h$ already proves exponential growth. A parity count gives the stronger constant in Theorem~\ref{thm:all}.

\begin{lemma}[Partial triangle expansion]\label{lem:fisher}
Suppose $G$ is obtained from a connected bridgeless cubic graph $H$ on $h$ vertices by expanding $k$ distinct vertices into triangles. Then
\[
                         m(G)\ge2^{k-h/2+1}.
\]
\end{lemma}
\begin{proof}
Choose a spanning $2$-factor $F$ of $H$ by complementing a perfect matching. At each unexpanded vertex protect one incident edge of $F$. Let $P$ be the protected set; $|P|\le h-k$. For any even subgraph $Z$ of $H-P$, the symmetric difference $F\triangle Z$ has even degree everywhere and retains a protected edge at every unexpanded vertex. Its degree there is exactly two, and at an expanded vertex it is zero or two. Its complement specifies a matching upstairs. One selected external edge at a triangle forces its opposite internal edge; three external edges cover the triangle already. Different $Z$ give different matchings. The binary cycle space of $H-P$ has dimension
\[
 |E(H-P)|-h+c(H-P)\ge h/2+1-|P|\ge k-h/2+1,
\]
where $c(H-P)\ge1$ counts its connected components.
\end{proof}
For a full expansion, every even subgraph is allowed, recovering $m(G)=2^{h/2+1}$, the cubic Fisher graph count~\cite{fisher,cly}. Protecting a single edge at each unexpanded vertex is what permits the partial form.

Apply the lemma to $H=G'$. Since $n=h+2k$,
\[
                  L\ge n/2-h+1,\qquad h\le206L.
\]
Hence $n+2\le414L$, proving Theorem~\ref{thm:all}. The original two-vertex graph has three matchings, and the emptied-tree case has six vertices and at least three, covering the small exceptions. Both counts multiply over connected components. For $D$, the three-cut row system is a direct sum over the components, so $D$ is additive as well.

\section{Reading the bounds and the supplementary files}
The numerical improvement from the earlier draft's $420$ to $414$ comes from~\eqref{eq:radius} and the local constant $206$. For the second theorem, keeping the separate bipartite dimension in~\eqref{eq:dimension} improves the earlier $105$ to $86$. The constants in~\eqref{eq:piececlaims} expose where further improvements would enter. In particular, improving entropy within the pieces strengthens both statements at once. The ten-state argument, conditional gluing, and protected-edge parity count have proofs above requiring no computational assumption.

The source archive contains this PDF, its complete \texttt{Lovasz\_Plummer.tex}, \texttt{verify.py}, \texttt{README.txt} and \texttt{verification.txt}. Compile the TeX with pdfLaTeX twice. The Python script uses only the standard library. It reproduces the numerical margins in Section~\ref{sec:local}, checks the ten-node transition lemma by exact integer enumeration, and checks the partial-expansion correspondence on small examples. These are consistency checks supplementing the written proofs. The README gives the precise commands and explains the files; \texttt{verification.txt} records the checking script's output. The project is suitable for a team to check the gluing and recovery arguments, verify the new estimates, examine the claimed simplification, and improve the exposition and constants.

\lead{AI declaration.} The mathematical derivations, literature comparisons, exposition, diagrams and checking script were generated with ChatGPT/Codex at the submitter's request. The draft was revised after automated mathematical review and source inspection. The submitter specified the research problem and the goals for simplification and attribution. The manuscript has no attributed human author; authorship of a later paper is to reflect its contributors' mathematical work. The proposed new statements and arguments await independent verification.

\end{document}